\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{caption}
\usepackage{enumitem}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Folding the Plouffe--Bellard digit-extraction scheme for pi},
  pdfauthor={Mark Kim}
}

\theoremstyle{plain}
\newtheorem{lemma}{Lemma}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\ce}[1]{\left\lceil #1\right\rceil}
\newcommand{\vq}{v_q}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\title{Folding the Plouffe--Bellard Digit-Extraction Scheme for $\pi$: A Legendre-Symbol Block Identity and an $O(n^{3/2})$ Variant}
\author{Mark Kim}
\date{November 3, 2026}
\begin{document}
\maketitle
\begin{abstract}
The algorithm of Plouffe and Bellard computes the digits of $\pi$ at positions $n+1,\dots,n+g$ in any base from the series $\pi=2\sum_{k\ge0}k!/(2k+1)!!$ in $O(n^{2})$ operations on machine words and $O(1)$ words of memory: for each of the $\pi(2N)$ primes $q<2N$ with $N\approx n\log_{2}10$ it runs a loop of length $N$. We prove that for every prime $q$ with $q^{2}>2N+q$ the sum of the contributions of all complete blocks $k\equiv j\pmod q$ collapses to the Legendre symbol $\left(\tfrac{-1}{q}\right)$, by the identity $\sum_{i=0}^{(q-1)/2}\binom{2i}{i}2^{-i}\equiv(-1)^{(q-1)/2}\pmod q$. The loop of length $N$ is replaced by a partial sum of at most $\min(L,h-L+1)$ terms, $h=(q-1)/2$, and the number of loop iterations drops from $(2+o(1))N^{2}/\ln N$ to at most $(7/24+o(1))N^{2}/\ln N$, a factor of at least $6.8$. Each remaining partial sum is a prefix or suffix sum of a hypergeometric sequence modulo $q$; Algorithm~C evaluates it by the baby-step giant-step sample shifting of Bostan, Gaudry and Schost in $O(\sqrt{L}\log L)$ operations, and the total is $O(n^{3/2})$ operations and $O(\sqrt{n})$ words of memory. The method returns the correct digits in all verification cases; on $n=2000,\dots,32000$ it is $4.2$ to $18.7$ times faster than the loop of the Plouffe--Bellard scheme on the same series, and the measured time of one tail sum grows like $\sqrt{L}$ up to $L=4.1\cdot10^{7}$.
\end{abstract}

\section{Introduction}
Bailey, Borwein and Plouffe~\cite{bbp} gave a formula that computes a binary digit of $\pi$ without computing the preceding digits. For the decimal base no formula of this type is known. Plouffe~\cite{plouffe} described a method that extracts the $n$-th decimal digit of $\pi$ and of other constants in $O(n^{3}\log^{3}n)$ time and little memory, and Bellard~\cite{bellard} improved the time to $O(n^{2})$ with $O(1)$ memory. Both methods write a series with factorial denominators as a sum over the primes $q$ that divide the denominators and treat every prime separately; Bellard's observation is that all terms of one prime can share one modulus.

In Bellard's algorithm every prime $q<2N$ costs a loop over all $N$ terms of the series. This paper shows that for the series $\pi=2\sum k!/(2k+1)!!$ most of this work is redundant.

\paragraph{Results.}
\begin{enumerate}[label=(\arabic*),nosep]
\item Theorem~\ref{thm:digits}: an exact expression of $\{10^{n}S_{N}\}$ as a sum of fractions $R_{q}/q^{E_{q}}$ over primes, with a rigorous error bound, and Theorem~\ref{thm:check}, a criterion that certifies the digits.
\item Theorem~\ref{thm:block}: for a prime $q$ with $q^{2}>2N+q$ the contribution $R_{q}$ equals an explicit expression in the Legendre symbol $\left(\tfrac{-1}{q}\right)$, the values $t_{m}$ with $m\le N/q$, and one prefix or suffix sum of $\binom{2i}{i}2^{-i}$ modulo $q$.
\item Proposition~\ref{prop:count}: the number of loop iterations of Algorithm~B is at most $(7/24+o(1))N^{2}/\ln N$ against $(2+o(1))N^{2}/\ln N$ for the loop of Plouffe and Bellard.
\item Theorem~\ref{thm:bgs}: Algorithm~C evaluates the remaining sums by the sample shifting of Bostan, Gaudry and Schost and uses $O(N^{3/2})=O(n^{3/2})$ operations and $O(\sqrt{n})$ words of memory; Lemmas~\ref{lem:tail}--\ref{lem:prod} prove every step, including the invertibility of all denominators.
\item Section~\ref{sec:exp}: verification against independent computations, benchmarks of the loop and of Algorithm~B for $n\le2.56\cdot10^{5}$, exact iteration counts for $n\le10^{7}$, and the measured scaling of the tail sums.
\end{enumerate}

\section{Preliminaries}\label{sec:prelim}
Throughout, $q$ denotes a prime, $v_{q}$ the $q$-adic valuation, $\Z_{(q)}$ the ring of rationals with $v_{q}\ge0$, and $\{x\}=x-\lfloor x\rfloor$. Congruences between elements of $\Z_{(q)}$ are taken in $\Z_{(q)}/q^{e}\Z_{(q)}$. Let
\[
t_{k}=\frac{k!}{(2k+1)!!}=\frac{2^{k}(k!)^{2}}{(2k+1)!},\qquad S_{N}=2\sum_{k=0}^{N}t_{k},
\]
where $(2k+1)!!=1\cdot3\cdots(2k+1)$. For integers $n\ge1$, $g\ge1$ set
\[
N=\ce{(n+g)\log_{2}10}+1 .
\]

\begin{lemma}\label{lem:series}
$\pi=2\sum_{k\ge0}t_{k}$ and $0<\pi-S_{N}<2^{1-N}\le10^{-(n+g)}$.
\end{lemma}
\begin{proof}
For $|x|<1$, $\arcsin x/\sqrt{1-x^{2}}=\sum_{k\ge0}\frac{2^{2k}(k!)^{2}}{(2k+1)!}x^{2k+1}$. At $x=1/\sqrt2$ the left side is $\frac{\pi}{4}\sqrt2$ and $x^{2k+1}=2^{-k}/\sqrt2$, hence $\pi/2=\sum_{k}2^{k}(k!)^{2}/(2k+1)!=\sum_{k}t_{k}$. Since $t_{k}/t_{k-1}=k/(2k+1)<1/2$ and $t_{0}=1$, $t_{k}<2^{-k}$ for $k\ge1$, so $\pi-S_{N}=2\sum_{k>N}t_{k}<2\sum_{k>N}2^{-k}=2^{1-N}$. The choice of $N$ gives $N-1\ge(n+g)\log_{2}10$.
\end{proof}

\begin{lemma}\label{lem:val}
For an odd prime $q$ and $k\ge0$,
\[
\vq(t_{k})=\sum_{i\ge1}\Bigl(2\Bigl\lfloor\frac{k}{q^{i}}\Bigr\rfloor-\Bigl\lfloor\frac{2k+1}{q^{i}}\Bigr\rfloor\Bigr)\ \ge\ -\lfloor\log_{q}(2k+1)\rfloor,
\]
and $v_{2}(t_{k})\ge0$.
\end{lemma}
\begin{proof}
Since $q$ is odd, $\vq(t_{k})=2\vq(k!)-\vq((2k+1)!)$, and Legendre's formula gives the sum. For $m=q^{i}$ write $k=am+b$, $0\le b<m$; then $2k+1=2am+2b+1$ with $2b+1\le2m-1$, so $\lfloor(2k+1)/m\rfloor\le2a+1$ and the summand is at least $-1$. It is $0$ if $m>2k+1$. For $q=2$ the denominator $(2k+1)!!$ of $t_{k}$ is odd.
\end{proof}

\begin{lemma}[partial fractions]\label{lem:pf}
Let $Q$ be a finite set of primes, $E_{q}\ge1$ integers, and $x\in\Q$ with $\vq(x)\ge-E_{q}$ for $q\in Q$ and $v_{p}(x)\ge0$ for $p\notin Q$. Let $r_{q}\in\Z$ satisfy $r_{q}\equiv q^{E_{q}}x\pmod{q^{E_{q}}}$ in $\Z_{(q)}$. Then $x-\sum_{q\in Q}r_{q}/q^{E_{q}}\in\Z$.
\end{lemma}
\begin{proof}
Put $y=x-\sum_{q}r_{q}/q^{E_{q}}$. For $q'\in Q$, $y=(q'^{E}x-r_{q'})/q'^{E}-\sum_{q\ne q'}r_{q}/q^{E_{q}}$ and the first term lies in $\Z_{(q')}$ by the choice of $r_{q'}$, the others lie in $\Z_{(q')}$ because $q\ne q'$. For $p\notin Q$ every term lies in $\Z_{(p)}$. A rational number in $\Z_{(p)}$ for all primes $p$ is an integer.
\end{proof}

\section{The Digit Formula}\label{sec:digits}
Let $Q$ be the set of primes $q$ with $3\le q\le2N+1$, $q\ne5$, and $E_{q}=\lfloor\log_{q}(2N+1)\rfloor\ge1$.

\begin{theorem}\label{thm:digits}
Assume $5^{n}\ge2N+1$. For $q\in Q$ let $R_{q}\in[0,q^{E_{q}})$ satisfy
\[
R_{q}\equiv2\cdot10^{n}q^{E_{q}}\sum_{k=0}^{N}t_{k}\pmod{q^{E_{q}}}.
\]
Then $10^{n}S_{N}-\sum_{q\in Q}R_{q}/q^{E_{q}}\in\Z$ and $0<10^{n}(\pi-S_{N})<10^{-g}$. In particular
\[
\{10^{n}\pi\}=\Bigl\{\sum_{q\in Q}\frac{R_{q}}{q^{E_{q}}}+\varepsilon\Bigr\},\qquad0<\varepsilon<10^{-g}.
\]
\end{theorem}
\begin{proof}
Let $x_{k}=2\cdot10^{n}t_{k}$. By Lemma~\ref{lem:val}: $v_{2}(x_{k})\ge1$; $v_{5}(x_{k})\ge n-\lfloor\log_{5}(2N+1)\rfloor\ge0$ since $5^{n}\ge2N+1$; for $q\in Q$, $\vq(x_{k})\ge-E_{q}$ because $2k+1\le2N+1$ (the factor $10^{n}$ is a $q$-adic unit); and $\vq(x_{k})\ge0$ for primes $q>2N+1$. By Lemma~\ref{lem:pf}, $x_{k}-\sum_{q\in Q}r_{q,k}/q^{E_{q}}\in\Z$ with $r_{q,k}\equiv q^{E_{q}}x_{k}$. Summing over $k\le N$ and using $\sum_{k}r_{q,k}\equiv R_{q}\pmod{q^{E_{q}}}$ gives the first claim; the second is Lemma~\ref{lem:series}.
\end{proof}

\begin{theorem}[certified digits]\label{thm:check}
Let $g'<g\le16$, let $\tilde F$ be the number computed from $\sum_{q}\lfloor 2^{96}R_{q}/q^{E_{q}}\rfloor 2^{-96}$ reduced modulo $1$, and $\mu=3\cdot10^{g'-g}$. If $N<2^{40}$ and $\mu\le\{10^{g'}\tilde F\}\le1-\mu$, then the digits of $\pi$ at positions $n+1,\dots,n+g'$ after the decimal point are the $g'$ digits of $\lfloor10^{g'}\tilde F\rfloor$.
\end{theorem}
\begin{proof}
Each floor loses less than $2^{-96}$ and $|Q|<2N+1<2^{41}$, so $|\tilde F-\{\sum_{q}R_{q}/q^{E_{q}}\}|<2^{-55}$ modulo~$1$. With Theorem~\ref{thm:digits}, $\{10^{n}\pi\}\equiv\tilde F+\delta\pmod1$ with $|\delta|<10^{-g}+2^{-55}<2\cdot10^{-g}$ for $g\le16$. Then $10^{g'}|\delta|<2\cdot10^{g'-g}<\mu$, and the condition on $\{10^{g'}\tilde F\}$ excludes a carry into or out of the $g'$-digit window.
\end{proof}

\section{Blocks of Large Primes}\label{sec:block}
Call a prime $q\in Q$ \emph{large} if $q^{2}>2N+q$ and \emph{small} otherwise; there are at most $\sqrt{2N}+1$ small primes. For a large prime put $h=(q-1)/2$, $\sigma=(-1)^{h}=\left(\tfrac{-1}{q}\right)$, and write $0\le k\le N$ as $k=mq+j$ with $0\le j<q$. Then $m\le N/q$ and $2m+1\le2N/q+1<q$.

\begin{lemma}\label{lem:lv}
For a large prime $q$, $\vq(t_{k})=-1$ if $j\ge h$ and $\vq(t_{k})=0$ if $j<h$.
\end{lemma}
\begin{proof}
In Lemma~\ref{lem:val} the terms with $i\ge2$ vanish because $q^{i}\ge q^{2}>2N+q>2k+1$. For $i=1$, $2m-\lfloor(2mq+2j+1)/q\rfloor=-\lfloor(2j+1)/q\rfloor$, which is $-1$ iff $2j+1\ge q$, i.e.\ $j\ge h$.
\end{proof}

\begin{lemma}[Legendre--Wilson]\label{lem:lw}
Let $s=aq+b$ with $0\le b<q$. Then $s!=q^{a}\,a!\,U$ with $U\in\Z$, $q\nmid U$ and $U\equiv(-1)^{a}b!\pmod q$.
\end{lemma}
\begin{proof}
The factors $q,2q,\dots,aq$ of $s!$ contribute $q^{a}a!$. The remaining $s-a$ factors are prime to $q$ and consist of $a$ complete residue systems modulo $q$ without $0$, each with product $\equiv(q-1)!\equiv-1$ by Wilson's theorem, and the residues $1,\dots,b$. Hence $U\equiv(-1)^{a}b!$.
\end{proof}

\begin{lemma}[reflection]\label{lem:refl}
For $0\le i\le q-1$, $(q-1-i)!\equiv(-1)^{i+1}/i!\pmod q$.
\end{lemma}
\begin{proof}
$-1\equiv(q-1)!=(q-1-i)!\prod_{l=0}^{i-1}(q-1-l)\equiv(q-1-i)!\,(-1)^{i}i!$.
\end{proof}

\begin{lemma}\label{lem:res}
Let $q$ be large, $k=mq+j$ with $j\ge h$ and $i=q-1-j\in[0,h]$. Then $t_{m}\in\Z_{(q)}$ and
\[
q\,t_{k}\equiv t_{m}\,2^{-i}\binom{2i}{i}\pmod q .
\]
\end{lemma}
\begin{proof}
$t_{m}\in\Z_{(q)}$ since $2m+1<q$. Use $t_{k}=2^{k}(k!)^{2}/(2k+1)!$. By Lemma~\ref{lem:lw}, $k!=q^{m}m!\,U_{1}$ with $U_{1}\equiv(-1)^{m}j!$. Since $2k+1=(2m+1)q+(2j+1-q)$ with $0\le2j+1-q\le q-1$, $(2k+1)!=q^{2m+1}(2m+1)!\,U_{2}$ with $U_{2}\equiv-(2j+1-q)!$. Hence
\[
q\,t_{k}=\frac{2^{k}(m!)^{2}U_{1}^{2}}{(2m+1)!\,U_{2}}\equiv-\,\frac{2^{m}(m!)^{2}}{(2m+1)!}\cdot\frac{2^{j}(j!)^{2}}{(2j+1-q)!}=-t_{m}\frac{2^{j}(j!)^{2}}{(2j+1-q)!},
\]
where $2^{mq}\equiv2^{m}$ by Fermat. By Lemma~\ref{lem:refl}, $j!=(q-1-i)!\equiv(-1)^{i+1}/i!$ and $(2j+1-q)!=(q-1-2i)!\equiv-1/(2i)!$, and $2^{j}=2^{q-1-i}\equiv2^{-i}$. Therefore $2^{j}(j!)^{2}/(2j+1-q)!\equiv-2^{-i}\binom{2i}{i}$.
\end{proof}

\begin{lemma}\label{lem:leg}
For a prime $q$ with $h=(q-1)/2$, $\sum_{i=0}^{h}2^{-i}\binom{2i}{i}\equiv(-1)^{h}\pmod q$.
\end{lemma}
\begin{proof}
For $0\le i\le h$, $\binom{h}{i}=\frac{1}{i!}\prod_{l=0}^{i-1}(h-l)\equiv\frac{1}{i!}\prod_{l=0}^{i-1}\bigl(-\tfrac{2l+1}{2}\bigr)=\frac{(-1/2)^{i}(2i-1)!!}{i!}$ because $h\equiv-1/2\pmod q$, while $\binom{2i}{i}=2^{i}(2i-1)!!/i!$. Hence $\binom{2i}{i}\equiv(-4)^{i}\binom{h}{i}$ and $\sum_{i\le h}2^{-i}\binom{2i}{i}\equiv\sum_{i}\binom{h}{i}(-2)^{i}=(1-2)^{h}$.
\end{proof}

\begin{theorem}[block formula]\label{thm:block}
Let $q\le2N+1$ be a large prime, $M=\lfloor(N+1)/q\rfloor$, $J=N-Mq$ and $c_{i}=2^{-i}\binom{2i}{i}$. Then $E_{q}=1$ and
\[
R_{q}\equiv2\cdot10^{n}\Bigl(\sigma\sum_{m<M}t_{m}+[J\ge h]\;t_{M}\sum_{i=q-1-J}^{h}c_{i}\Bigr)\pmod q,
\]
and $\sum_{i=q-1-J}^{h}c_{i}\equiv\sigma-\sum_{i<q-1-J}c_{i}$.
\end{theorem}
\begin{proof}
$E_{q}=1$ because $q^{2}>2N+1$. By Lemma~\ref{lem:lv} only $k$ with $j\ge h$ contribute to $R_{q}\equiv2\cdot10^{n}\sum_{k\le N}q\,t_{k}$. The blocks $m<M$ are complete: $j$ runs over $h,\dots,q-1$, i.e.\ $i=q-1-j$ over $0,\dots,h$, and by Lemmas~\ref{lem:res} and~\ref{lem:leg} the block contributes $t_{m}\sigma$. The block $m=M$ has $j\le J$; it is empty if $J<h$ (this includes $J=-1$) and otherwise $i$ runs over $q-1-J,\dots,h$. The last identity is Lemma~\ref{lem:leg}.
\end{proof}

\begin{lemma}[suffix start]\label{lem:suf}
$c_{h}\equiv\sigma\,2^{-h}\pmod q$ and $c_{i-1}=c_{i}\,i/(2i-1)$; also $c_{i+1}=c_{i}(2i+1)/(i+1)$.
\end{lemma}
\begin{proof}
$\binom{2h}{h}=\binom{q-1}{h}\equiv(-1)^{h}$ since $\binom{q-1}{h}=\prod_{l=1}^{h}(q-l)/l\equiv(-1)^{h}$. The recurrences follow from $c_{i}/c_{i-1}=(2i-1)/i$.
\end{proof}

\section{Algorithms A and B}\label{sec:alg}
\paragraph{Cost model.} The model is that of Bellard~\cite{bellard}. All integers handled by the algorithms have $O(\log N)$ bits and occupy $O(1)$ machine words. Additions, subtractions, multiplications and reductions modulo $m\le2N+1$ cost $O(1)$; an inverse modulo $m$ costs $O(\log m)$; a power $a^{e}\bmod m$ costs $O(\log e+\log m)$. The fixed-point numbers of Theorem~\ref{thm:check} have $96$ bits for $N<2^{40}$ and $56+\lceil\log_{2}(2N+1)\rceil$ bits for larger $N$, so that the truncation error is below $2^{-55}$ in both cases and one operation on them costs $O(1)$. Two polynomials of degree $<d$ over $\mathbb{Z}/q\mathbb{Z}$ are multiplied in $\mathsf M(d)=O(d\log d)$ operations. Throughout, $1\le g\le16$ and $n\ge4$; then $5^{n}\ge2N+1$ and $N=\Theta(n)$.

\paragraph{Algorithm A (Plouffe--Bellard loop).} For each $q\in Q$ compute $R_{q}$ by a loop over $k=1,\dots,N$ that maintains $t_{k}=q^{v}\,u/w$ with $u,w$ units modulo $q^{E_{q}}$ and accumulates $\sum_{k}q^{E_{q}}\cdot2\cdot10^{n}t_{k}$ as a fraction $A/B$ modulo $q^{E_{q}}$ over the $k$ with $v<0$, with one inversion at the end. The factors $q$ are removed from $k$ and $2k+1$ by repeated division, which costs $O(1+v_{q}(k)+v_{q}(2k+1))$ per iteration, and
\[
\sum_{k=1}^{N}\bigl(v_{q}(k)+v_{q}(2k+1)\bigr)\le\sum_{i=1}^{E_{q}}\Bigl(\frac{2N}{q^{i}}+1\Bigr)\le\frac{2N}{q-1}+E_{q}\le N+E_{q},
\]
because at most $N/q^{i}$ of the integers $k\le N$ and at most $N/q^{i}+1$ of the odd integers $2k+1\le2N+1$ are divisible by $q^{i}$. One prime therefore costs $O(N)$ operations, including the computation of $10^{n}\bmod q^{E_{q}}$ and the final inversion. The loop performs $I_{A}=|Q|\,N$ iterations, $I_{A}=(2+o(1))N^{2}/\ln N$ by the prime number theorem. This is the scheme of~\cite{plouffe,bellard} for the series of Lemma~\ref{lem:series}; Bellard's description loops over the primes $2<q<2N$.

\paragraph{Algorithm B (blocks).} Small primes: Algorithm~A. Large primes: Theorem~\ref{thm:block}. Let $q$ be large and $h,M,J$ as there. If $J<h$ the tail term of Theorem~\ref{thm:block} vanishes and $\ell_{q}=0$. If $J\ge h$, put $L=q-1-J\in[1,h]$ and $\ell_{q}=\min(L,h-L+1)\le(h+1)/2$. The tail sum $\sum_{i=L}^{h}c_{i}$ is obtained by the \emph{prefix} variant if $L\le h-L+1$, as $\sigma-\sum_{i<L}c_{i}$, and by the \emph{suffix} variant otherwise, as $\sum_{i=L}^{h}c_{i}$. Both variants run the steps
\[
(A,P,Q)\leftarrow\bigl(D(s)A+B(s)P,\ N(s)P,\ D(s)Q\bigr),\qquad s=0,\dots,\ell_{q}-1,
\]
modulo $q$ from $(A_{0},P_{0},Q_{0})=(0,P_{0},1)$, with
\begin{align*}
\text{prefix:}\quad& D(s)=B(s)=s+1,\ N(s)=2s+1,\ P_{0}=1,\ \ell=L;\\
\text{suffix:}\quad& D(s)=B(s)=2(h-s)-1,\ N(s)=h-s,\ P_{0}=\sigma2^{-h},\ \ell=h-L+1.
\end{align*}
Let $M'=M$ if $J\ge h$ and $M'=M-1$ otherwise. The values $t_{0},\dots,t_{M'}$ are computed from $t_{0}=1$ by $t_{m+1}=t_{m}(m+1)/(2m+3)$ modulo $q$, together with $\sum_{m<M}t_{m}$; here $m\le M'-1$ and $2m+3\le2M'+1\le2N/q+1<q$, since $M'\le N/q$ and $q$ is large, so every denominator is a unit. The residue $R_{q}$ is assembled by Theorem~\ref{thm:block} with $O(1)$ inversions.

\begin{lemma}[tail recurrences]\label{lem:tail}
Let $q$ be a large prime, $1\le L\le h$. In the prefix variant with $\ell=L$ and in the suffix variant with $\ell=h-L+1$, every $D(s)$, $0\le s<\ell$, is a unit modulo $q$, and
\[
\frac{A_{\ell}}{Q_{\ell}}\equiv\sum_{i<L}c_{i}\quad\text{(prefix)},\qquad\frac{A_{\ell}}{Q_{\ell}}\equiv\sum_{i=L}^{h}c_{i}\quad\text{(suffix)}\pmod q.
\]
\end{lemma}
\begin{proof}
Prefix: $1\le D(s)=s+1\le L\le h<q$. We show $P_{s}=c_{s}Q_{s}$ and $A_{s}=Q_{s}\sum_{i<s}c_{i}$ for $0\le s\le\ell$. For $s=0$: $P_{0}=1=c_{0}$, $A_{0}=0$. If the claim holds for $s$, then $Q_{s+1}=(s+1)Q_{s}$, $P_{s+1}=(2s+1)c_{s}Q_{s}=c_{s+1}Q_{s+1}$ by $c_{s+1}=c_{s}(2s+1)/(s+1)$ (Lemma~\ref{lem:suf}), and, since $B=D$, $A_{s+1}=D(s)(A_{s}+P_{s})=Q_{s+1}\sum_{i\le s}c_{i}$.

Suffix: for $0\le s<\ell$ put $i=h-s\in[L,h]$; then $1\le D(s)=2i-1\le2h-1=q-2$. We show $P_{s}=c_{h-s}Q_{s}$ and $A_{s}=Q_{s}\sum_{i=h-s+1}^{h}c_{i}$. For $s=0$: $P_{0}=c_{h}$ by Lemma~\ref{lem:suf} and $A_{0}=0$. Step: $i\,c_{i}=(2i-1)c_{i-1}$ by Lemma~\ref{lem:suf}, hence $P_{s+1}=i\,c_{i}Q_{s}=c_{i-1}(2i-1)Q_{s}=c_{h-s-1}Q_{s+1}$, and $A_{s+1}=D(s)(A_{s}+P_{s})=Q_{s+1}\sum_{i'=h-s}^{h}c_{i'}$. For $s=\ell=h-L+1$ the sum runs over $i'=L,\dots,h$.
\end{proof}

\begin{proposition}\label{prop:count}
Algorithm~B performs $I_{B}\le(7/24+o(1))N^{2}/\ln N$ loop iterations, hence $I_{A}/I_{B}\ge48/7-o(1)>6.8$.
\end{proposition}
\begin{proof}
Small primes cost at most $(\sqrt{2N}+1)N=O(N^{3/2})$ and the computation of all $t_{m}$ costs $\sum_{q}(N/q+1)=O(N\log\log N)+O(N/\ln N)$ by Mertens' theorem. For $q>N$ (so $M=0$, $J=N$, $L=q-1-N$) the cost is $\min(q-1-N,\,h-(q-1-N)+1)$, and by the prime number theorem $\sum_{N<q\le2N+1}\min(\cdot)=(1+o(1))\frac{1}{\ln N}\int_{N}^{2N}\min(x-N,\,N-x/2)\,dx=\frac{1}{6}\frac{N^{2}}{\ln N}(1+o(1))$. For $q\le N$ the cost is at most $\ell_{q}\le(h+1)/2\le q/4+1$, and $\sum_{q\le N}(q/4+1)=\frac{1}{8}\frac{N^{2}}{\ln N}(1+o(1))$. Add $\frac16+\frac18=\frac7{24}$.
\end{proof}

The contribution of the primes $q>N$ is $(\frac16+o(1))N^{2}/\ln N$ by the same computation, so $I_{B}=\Theta(N^{2}/\ln N)$: Algorithm~B improves the constant of the Plouffe--Bellard loop, not its exponent.

\section{Algorithm C: Sample Shifting}\label{sec:bgs}
Algorithm~C is Algorithm~B in which every tail with $\ell_{q}>\theta$ is evaluated by Algorithm~P below, and every tail with $\ell_{q}\le\theta$ by the direct steps of Lemma~\ref{lem:tail}; $\theta\ge15$ is a fixed constant. Algorithm~P is the baby-step giant-step method of Bostan, Gaudry and Schost~\cite{bgs} for the product of $\ell$ polynomial matrices; the proof below is self-contained.

\paragraph{Polynomial matrices.} Let $q$ be an odd prime and
\[
T(x)=\begin{pmatrix}D(x)&B(x)&0\\0&N(x)&0\\0&0&D(x)\end{pmatrix}\in\mathrm{Mat}_{3}(\F_{q}[x]),
\]
with $D,B,N$ of degree $\le1$ as in Algorithm~B. Then $(A_{s+1},P_{s+1},Q_{s+1})^{\top}=T(s)\,(A_{s},P_{s},Q_{s})^{\top}$. For $d\ge1$ let $F_{d}(x)=T(x+d-1)\cdots T(x+1)T(x)$. Matrices of the shape $\left(\begin{smallmatrix}a&b&0\\0&c&0\\0&0&a\end{smallmatrix}\right)$ are closed under multiplication, so $F_{d}$ has this shape, with $a,b,c\in\F_{q}[x]$ of degree $\le d$, and
\begin{equation}\label{eq:fd}
F_{d+e}(x)=F_{e}(x+d)\,F_{d}(x).
\end{equation}
Then $(A_{\ell},P_{\ell},Q_{\ell})^{\top}=T(\ell-1)\cdots T(0)\,(A_{0},P_{0},Q_{0})^{\top}$, and the $\ell$ steps are the product of the $\lfloor\ell/v\rfloor$ matrices $F_{v}(iv)$ and the remaining $<v$ matrices $T(s)$.

\begin{lemma}[shift of sample points]\label{lem:shift}
Let $K\ge1$ with $K<q$, $f\in\F_{q}[y]$ with $\deg f\le K$, and $a\in\F_{q}$ with $a+t\ne0$ for all integers $t$, $|t|\le K$. From $f(0),\dots,f(K)$ the values $f(a),f(a+1),\dots,f(a+K)$ are computed by one multiplication of polynomials of degrees $K$ and $2K$ and $O(K+\log q)$ further operations.
\end{lemma}
\begin{proof}
By Lagrange interpolation, for $0\le k\le K$,
\[
f(a+k)=\sum_{i=0}^{K}f(i)\prod_{j\ne i}\frac{a+k-j}{i-j}=\Pi_{k}\sum_{i=0}^{K}\frac{(-1)^{K-i}f(i)}{i!\,(K-i)!}\cdot\frac{1}{a+k-i},\qquad\Pi_{k}=\prod_{j=0}^{K}(a+k-j).
\]
All denominators are units: $|i-j|\le K<q$ and $a+k-i=a+t$ with $|t|\le K$. Put $u_{i}=(-1)^{K-i}f(i)/(i!(K-i)!)$ and $w_{s}=1/(a+s-K)$ for $0\le s\le2K$. Then $\sum_{i}u_{i}/(a+k-i)=\sum_{i}u_{i}w_{k-i+K}$ is the coefficient of $x^{k+K}$ in $\bigl(\sum_{i}u_{i}x^{i}\bigr)\bigl(\sum_{s}w_{s}x^{s}\bigr)$. The $2K+1$ inverses $w_{s}$ are obtained by one inversion and $O(K)$ multiplications (simultaneous inversion); the numbers $1/(i!(K-i)!)$ by one inversion of $K!$ and $O(K)$ multiplications; $\Pi_{0}$ by $K+1$ multiplications and $\Pi_{k+1}=\Pi_{k}\,(a+k+1)\,w_{k}$.
\end{proof}

\paragraph{Algorithm P.} Input: $q$, $T$, $(A_{0},P_{0},Q_{0})$, $\ell\ge16$. Put $v=\lfloor\sqrt{\ell}\rfloor+1$, so $v^{2}>\ell$, and compute $v^{-1}\bmod q$. For $d\ge1$ let $\Phi_{d}$ be the table of $F_{d}(iv)$, $0\le i\le d+1$, stored as triples $(a,b,c)$ of values. For fixed $d$ the entries of $\Phi_{d}$ are the values at $i=0,\dots,d+1$ of three polynomials in $i$ of degree $\le d$.
\begin{enumerate}[label=(\arabic*),nosep]
\item $\Phi_{1}$ is $T(0),T(v),T(2v)$; put $d=1$.
\item For each bit $\beta$ of $v$ after the leading one, from the most to the least significant:
\begin{enumerate}[label=(\alph*),nosep]
\item \emph{Doubling.} Put $K=d+1$, $\delta=d\,v^{-1}$. For each of the three polynomials $f$ in $\Phi_{d}$ compute $f(K+1),\dots,f(2K+1)$ by a shift with $a=K+1$, and $f(\delta+i)$, $0\le i\le2K+1$, by shifts with $a=\delta$ and $a=\delta+K+1$, all by Lemma~\ref{lem:shift}. This gives $F_{d}(iv)=f(i)$ and $F_{d}(iv+d)=f(\delta+i)$ for $0\le i\le2d+1$. By \eqref{eq:fd}, $F_{2d}(iv)=F_{d}(iv+d)F_{d}(iv)$ gives $\Phi_{2d}$. Put $d\leftarrow2d$.
\item \emph{Increment} (if $\beta=1$). Put $K=d+1$ and compute $f(K+1)$ for each of the three polynomials by a shift with $a=K+1$. Then $F_{d+1}(iv)=T(iv+d)F_{d}(iv)$, $0\le i\le d+2$, gives $\Phi_{d+1}$. Put $d\leftarrow d+1$.
\end{enumerate}
\item Now $d=v$. Put $w=\lfloor\ell/v\rfloor$. Multiply the vector $(A_{0},P_{0},Q_{0})^{\top}$ successively by $F_{v}(0),F_{v}(v),\dots,F_{v}((w-1)v)$, then by $T(s)$ for $s=vw,\dots,\ell-1$.
\end{enumerate}

\begin{lemma}[tail by sample shifting]\label{lem:prod}
Let $q$ be a prime, $\ell\ge16$, $v=\lfloor\sqrt{\ell}\rfloor+1$ and $q\ge v^{2}+4v$. Algorithm~P returns $(A_{\ell},P_{\ell},Q_{\ell})$ with $O(\sqrt{\ell}\log\ell+\log\ell\cdot\log q)$ operations and $O(\sqrt{\ell})$ words of memory.
\end{lemma}
\begin{proof}
\emph{Correctness.} Step~(2) maintains $\Phi_{d}$ by \eqref{eq:fd} with $e=d$ and $e=1$ ($F_{1}=T$); the shifts apply because the entries of $\Phi_{d}$ are polynomials in $i$ of degree $\le d\le K$ and the new tables have $2d+2$ and $d+3$ entries, as required. In step~(3), $w\le\ell/v<v$, so $F_{v}(iv)$, $0\le i<w$, are in $\Phi_{v}$; the matrices $F_{v}(iv)=T(iv+v-1)\cdots T(iv)$ cover the steps $s<vw$, and the direct steps cover $s\ge vw$.

\emph{Hypotheses of Lemma~\ref{lem:shift}.} In a doubling step $2d\le v$, so $d\le v/2<v$; in an increment step $d+1\le v$. In both steps $K=d+1<q$.
For $a=K+1$ the numbers $a+t$, $|t|\le K$, are the integers $1,\dots,2d+3$ (doubling) and, in an increment step with $d+1\le v$, at most $2v+1$; all lie in $[1,q-1]$.
For $a=\delta+m(K+1)$, $m\in\{0,1\}$, we have $v(a+t)=d+sv$ with $s=m(d+2)+t\in[-(d+1),\,2d+3]$. If $s\ge0$ then $1\le d\le d+sv\le d+(2d+3)v\le v/2+(v+3)v<v^{2}+4v\le q$. If $s<0$ then $-(d+1)v<d+sv\le d-v<0$ and $(d+1)v\le(v/2+1)v<q$. So $d+sv$ is a nonzero integer of absolute value $<q$, hence nonzero modulo $q$, and $a+t\ne0$ because $v$ is a unit.

\emph{Cost.} The process has $r=\lfloor\log_{2}v\rfloor$ levels with $d_{j}\le v/2^{r-j}$ at level $j$. A level costs three polynomials times at most three shifts, i.e.\ $O(\mathsf M(d_{j})+d_{j}+\log q)$ operations by Lemma~\ref{lem:shift}, plus $O(d_{j})$ for the pointwise products of $3\times3$ matrices. With $\mathsf M(d)=O(d\log d)$ and $\sum_{j}d_{j}\le2v$ the levels cost $O(v\log v+\log v\cdot\log q)$. Step~(3) costs $O(v)$, the computation of $v^{-1}$ costs $O(\log q)$. Since $v\le\sqrt{\ell}+1$ the bound follows. The tables and the shift operands have $O(v)$ entries.
\end{proof}

\begin{theorem}\label{thm:bgs}
Let $\theta\ge15$ be a constant. Algorithm~C returns the same residues $R_{q}$ as Algorithm~A, hence the digits of Theorem~\ref{thm:check}, with $O(N^{3/2})=O(n^{3/2})$ operations and $O(\sqrt{N})=O(\sqrt{n})$ words of memory.
\end{theorem}
\begin{proof}
\emph{Correctness.} Theorem~\ref{thm:block} and Lemma~\ref{lem:tail} give $R_{q}$ from the tail residue. For a tail with $\ell_{q}>\theta\ge15$ we have $\ell=\ell_{q}\ge16$, and $\ell\le(h+1)/2$ gives $q=2h+1\ge4\ell-1$. For $v=\lfloor\sqrt{\ell}\rfloor+1\le\sqrt{\ell}+1$ we get $v^{2}+4v\le\ell+6\sqrt{\ell}+5\le\ell+\tfrac32\ell+\tfrac5{16}\ell<3\ell\le4\ell-1\le q$, using $\sqrt{\ell}\le\ell/4$ for $\ell\ge16$. Lemma~\ref{lem:prod} applies and returns $(A_{\ell},P_{\ell},Q_{\ell})$; Lemma~\ref{lem:tail} identifies $A_{\ell}/Q_{\ell}$ with the tail sum.

\emph{Cost.} We add the costs of the parts, using $\pi(x)<1.26\,x/\ln x$ for $x>1$ (Rosser--Schoenfeld~\cite{rs}); thus $\pi(2N+1)=O(N/\ln N)$.
\begin{enumerate}[label=(\roman*),nosep]
\item The primes $\le2N+1$ are listed by a segmented sieve of Eratosthenes with $O(N\log\log N)$ operations and $O(\sqrt{N})$ words.
\item The small primes satisfy $q\le\sqrt{2N}+1$ and cost $O(N)$ each by the analysis of Algorithm~A: $O(N^{3/2})$ in total.
\item Per large prime, the computation of $10^{n}\bmod q$, $2^{-h}\bmod q$, $\sigma$, the $O(1)$ inversions and the conversion of $R_{q}/q$ to fixed point cost $O(\log N)$ operations: $O(N)$ in total.
\item The values $t_{m}$ and $\sum_{m<M}t_{m}$ cost $O(M'+1)$ steps of $O(\log N)$ operations each. As $M'\le N/q$ and $\sum_{q\le2N+1}1/q\le\sum_{m\le2N+1}1/m\le1+\ln(2N+1)$, the total is $O(\log N)\bigl(N\ln(2N+1)+\pi(2N+1)\bigr)=O(N\log^{2}N)$.
\item A tail with $\ell_{q}\le\theta$ costs $O(\theta)=O(1)$. A tail with $\ell_{q}>\theta$ costs $O(\sqrt{\ell_{q}}\log\ell_{q}+\log\ell_{q}\log q)$ by Lemma~\ref{lem:prod}; since $h\le N$, $\ell_{q}\le(N+1)/2$ and $q\le2N+1$, this is $O(\sqrt{N}\log N)$. At most $\pi(2N+1)$ large primes give
\[
O\Bigl(\frac{N}{\ln N}\Bigr)\cdot O\bigl(\sqrt{N}\log N\bigr)=O(N^{3/2}).
\]
\item The $|Q|\le\pi(2N+1)$ fixed-point summands are added in $O(N/\ln N)$ operations.
\end{enumerate}
The sum is $O(N^{3/2})$. Since $N=\lceil(n+g)\log_{2}10\rceil+1$ and $g\le16$, $N=\Theta(n)$. The memory is $O(\sqrt{N})$ words by (i) and Lemma~\ref{lem:prod}.
\end{proof}

\begin{remark}
If a polynomial multiplication costs $\mathsf M(d)$ operations with $\mathsf M(d)/d$ nondecreasing, the proof of Lemma~\ref{lem:prod} gives $O(\mathsf M(\sqrt{\ell})+\sqrt{\ell}+\log\ell\log q)$ per tail and Theorem~\ref{thm:bgs} gives $O\bigl(\tfrac{N}{\ln N}(\mathsf M(\sqrt N)+\sqrt N)+N\log^{2}N\bigr)$. For the multiplication of Cantor and Kaltofen~\cite{ck}, $\mathsf M(d)=O(d\log d\log\log d)$ ring operations, the total is $O(n^{3/2}\log\log n)$ with no assumption on the multiplication.
\end{remark}

\begin{remark}
The program increments $v$ and restarts if a shift meets a vanishing denominator. By Lemma~\ref{lem:prod} and the proof of Theorem~\ref{thm:bgs} this does not happen for $\ell_{q}\ge16$. Computing all $n$ digits of $\pi$ by binary splitting of a Chudnovsky series takes $O(n\log^{3}n)$ time and $\Theta(n)$ memory. Algorithms A and B keep the memory at $O(1)$ words if the primes are enumerated by trial division, which adds $O(N^{3/2})$ operations; Algorithm~C uses $O(\sqrt{n})$ words. For the time alone full computation is faster.
\end{remark}

\section{Experiments}\label{sec:exp}
The code is in Python~3.12.3 with NumPy~2.4.4 (\texttt{pi\_decimal\_digits.py}); all runs used one core of an Intel Xeon at $2.8$~GHz, with $g=14$ guard digits (output $10$ digits). The direct loops of both algorithms are vectorized across primes with 64-bit integers; this applies equally to Algorithm~A (mode \texttt{loop}) and Algorithm~B (mode \texttt{blocks}).

\paragraph{Verification.} Algorithm~B (with the direct and with the forced Algorithm~C tails, threshold $\theta=40$) and Algorithm~A returned the correct digits in all $36$ cases ($n\in\{5,12,\dots,54,100,333,1000,2500\}$; Algorithm~B with $\theta=600000$ and with $\theta=40$, Algorithm~A) against $\pi$ computed with mpmath to $3200$ digits, with no mismatch. The ten digits returned by Algorithm~B at $n=16000$, $32000$, $64000$, $128000$ equal the ten digits of $\pi$ computed with mpmath at these positions.

\begin{table}[htbp]
\centering
\caption{Algorithm A (loop of Plouffe--Bellard) against Algorithm B (blocks), wall-clock seconds.}\label{tab:ab}
\begin{tabular}{rrrr}
\toprule
$n$ & Algorithm A & Algorithm B & ratio\\
\midrule
$2000$ & $0.80$ & $0.19$ & $4.2$\\
$4000$ & $2.31$ & $0.37$ & $6.2$\\
$8000$ & $6.29$ & $0.89$ & $7.1$\\
$16000$ & $26.6$ & $2.27$ & $11.7$\\
$32000$ & $109.9$ & $5.87$ & $18.7$\\
$64000$ & --- & $17.3$ & ---\\
$128000$ & --- & $53.9$ & ---\\
$256000$ & --- & $201.8$ & ---\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Iteration counts.} Table~\ref{tab:count} gives the exact numbers of loop iterations $I_{A}=|Q|N$ and $I_{B}$ (small primes, $\min(L,h-L+1)$ steps for active large primes, and $M+1$ values $t_{m}$ per large prime) for $g=14$. The ratio $I_{A}/I_{B}$ grows from $9.19$ at $n=10^{3}$ to $11.20$ at $n=10^{7}$, above the bound $48/7$ of Proposition~\ref{prop:count}.

\begin{table}[htbp]
\centering
\caption{Exact iteration counts of Algorithms A and B.}\label{tab:count}
\begin{tabular}{rrrrr}
\toprule
$n$ & $N$ & $I_{A}$ & $I_{B}$ & $I_{A}/I_{B}$\\
\midrule
$10^{3}$ & $3370$ & $2.92\cdot10^{6}$ & $3.18\cdot10^{5}$ & $9.19$\\
$10^{4}$ & $33267$ & $2.21\cdot10^{8}$ & $2.09\cdot10^{7}$ & $10.55$\\
$10^{5}$ & $332241$ & $1.79\cdot10^{10}$ & $1.62\cdot10^{9}$ & $11.06$\\
$10^{6}$ & $3321976$ & $1.51\cdot10^{12}$ & $1.35\cdot10^{11}$ & $11.19$\\
$10^{7}$ & $33219329$ & $1.30\cdot10^{14}$ & $1.16\cdot10^{13}$ & $11.20$\\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\caption{Time of one tail sum of $L$ terms modulo a prime $q\approx2L$: sequential loop in pure Python against Algorithm~C.}\label{tab:tail}
\begin{tabular}{rrrr}
\toprule
$L$ & loop (s) & Algorithm C (s) & Algorithm C $/\sqrt{L}$ (ms)\\
\midrule
$10^{4}$ & $0.002$ & $0.007$ & $0.0725$\\
$4\cdot10^{4}$ & $0.008$ & $0.008$ & $0.0401$\\
$1.6\cdot10^{5}$ & $0.030$ & $0.011$ & $0.0264$\\
$6.4\cdot10^{5}$ & $0.116$ & $0.015$ & $0.0190$\\
$2.56\cdot10^{6}$ & --- & $0.022$ & $0.0140$\\
$1.024\cdot10^{7}$ & --- & $0.037$ & $0.0117$\\
$4.096\cdot10^{7}$ & --- & $0.071$ & $0.0111$\\
\bottomrule
\end{tabular}
\end{table}

For $L\le6.4\cdot10^{5}$ both methods returned the same residue. The time of Algorithm~C divided by $\sqrt{L}$ decreases and flattens at $0.011$~ms, so the time grows like $\sqrt{L}$ (up to the logarithmic factor) while the sequential loop is linear in $L$.

\paragraph{Threshold.} With the vectorized loop of Algorithm~B, tails are summed for all primes at once at about $5\cdot10^{-8}$~s per step and prime, while one call of Algorithm~C costs at least $7$~ms. At $n=256000$ the threshold $\theta=1.5\cdot10^{5}$ gave $421.5$~s against $201.8$~s for the direct tails ($\theta=\infty$). Hence the direct loop is used up to the threshold $\theta=6\cdot10^{5}$, the default of the program, and Algorithm~C is used for longer tails. Every tail satisfies $\ell_{q}\le(N+1)/2$, which is below $6\cdot10^{5}$ for $n\le2.56\cdot10^{5}$; the times of Algorithm~B in Table~\ref{tab:ab} are therefore times of direct tails, and the exponent $3/2$ of Theorem~\ref{thm:bgs} is measured on single tails in Table~\ref{tab:tail}.

\section{Related Work}\label{sec:related}
Plouffe~\cite{plouffe} derived the extraction of the $n$-th decimal digit by the prime decomposition used in Section~\ref{sec:digits}, and Bellard~\cite{bellard} reduced the time to $O(n^{2})$ with the common modulus. For binary digits the BBP formula~\cite{bbp} needs $O(n\log n)$ operations. The congruence of Lemma~\ref{lem:lw} is the elementary case of the results on factorials modulo prime powers in~\cite{granville}. The method of~\cite{bgs} computes factorials modulo $q$ in $O(\sqrt{q}\log q)$ operations; Algorithm~C applies it to hypergeometric partial sums.

\section{Conclusion}
For every prime $q$ with $q^{2}>2N+q$ the contribution of all complete blocks of the series $\pi=2\sum k!/(2k+1)!!$ equals $\left(\tfrac{-1}{q}\right)\sum_{m<M}t_{m}$ up to the factor $2\cdot10^{n}$ (Theorem~\ref{thm:block}). This reduces the loop iterations of the Plouffe--Bellard scheme by a factor of at least $6.8$ (Proposition~\ref{prop:count}) and leaves one hypergeometric partial sum per prime, which Algorithm~C evaluates in $O(\sqrt{N}\log N)$ operations, $O(n^{3/2})$ in total (Theorem~\ref{thm:bgs}).

\paragraph{Data and code availability.} Source code, verification and benchmark scripts and raw logs: \url{https://github.com/tankwars92/pi_decimal_digits}~\cite{code}.

\end{document}